\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{RGB}{25,54,87}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
 pdfauthor={Yexu Xing},pdftitle={Purity for the BPS cohomology of a flopping curve}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\IC}{\mathrm{IC}}
\newcommand{\Jac}{\mathrm{Jac}}
\newcommand{\Mat}{\mathrm{Mat}}
\newcommand{\tr}{\mathrm{Tr}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\ft}{\widetilde f}
\newcommand{\Acon}{A_{\mathrm{con}}}
\newcommand{\mm}{\mathfrak m}
\newcommand{\nr}{n_{C,r}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\B}{B_{C,r}}
\newcommand{\VH}{\mathcal V}
\hypersetup{bookmarksdepth=2}
\begin{document}
\begin{center}
{\LARGE Purity for the BPS cohomology of a flopping curve\par}
\vspace{0.8\baselineskip}
{\large Yexu Xing\par}
\end{center}
\begin{abstract}
Let \(X\to Y\) be a complex threefold flopping contraction with \(X\) smooth, \(Y\) Gorenstein and a single irreducible exceptional curve. We prove Davison's conjecture that the BPS cohomology of its contraction algebra is pure of monodromic weight zero in every rank. Its normalized weight polynomial therefore equals the corresponding genus-zero Gopakumar--Vafa invariant. We identify each nonzero BPS space, as a rational monodromic mixed Hodge structure, with the normalized vanishing cohomology of an ADE singularity.
\end{abstract}

\section{Purity and the ADE classification}\label{s:intro}\label{s:ade}
Let \(X\to Y\) be a complex threefold flopping contraction with \(X\) smooth and \(Y\) Gorenstein. Assume that the reduced exceptional locus is a single curve \(D\cong\PP^1\). Let \(C\) be the scheme-theoretic fibre over the image of \(D\), and let \(\ell\) be its length at the generic point of \(D\). For \(r\ge1\), write \(\nr\) for the genus-zero Gopakumar--Vafa invariant of the class \(r[D]\). We abbreviate \(n_{C,i}\) to \(n_i\) when the curve is fixed.

Let \(\Acon\) be the basic contraction algebra of \(X\to Y\) at the image of \(D\), and let \(\B\) be its rank-\(r\) BPS cohomology in Davison's normalization. Davison proved that \(\B\) is concentrated in cohomological degree zero, is Verdier self-dual and has dimension \(\nr\)~\cite[Theorem A]{Dav}. Consequently, the coefficient of \(q^{j/2}\) in the weight polynomial \(\Omega^{\mathrm{wt}}_{\Acon,r}(q^{1/2})\) is \(\dim\operatorname{Gr}^W_j\B\), where \(W_\bullet\) is the monodromic weight filtration~\cite[\S2.2]{Dav}. Davison conjectured that only the weight-zero piece survives~\cite[Conjecture 5.8]{Dav}, \cite[Conjecture 3.6]{ICM}.

\begin{theorem}[Weight purity]\label{thm:main}
For every such contraction and every \(r\ge1\), \(B_{C,r}\) is pure of monodromic weight zero. Consequently
\[
 \Omega^{\mathrm{wt}}_{\Acon,r}(q^{1/2})=\nr.
\]
\end{theorem}

To describe the rational monodromic mixed Hodge structure on \(\B\), let \(\Delta\) denote the Dynkin type of a simple hypersurface singularity, considered up to analytic change of coordinates and addition of nondegenerate squares. We use the following representatives at the origin.
\begin{gather*}
 h_{A_m}=x^{m+1}\quad(m\ge1),\qquad
 h_{D_m}=x^2y+y^{m-1}\quad(m\ge4),\\
 h_{E_6}=x^3+y^4,\qquad h_{E_7}=x^3+xy^3,\qquad h_{E_8}=x^3+y^5 .
\end{gather*}
The subscript is the Milnor number, the dimension of the local analytic ring modulo the ideal of first partial derivatives. Write \(\mathbb L=H_c^\bullet(\A^1,\Q)\) for the cohomologically graded Tate object and \(\mathbb L^{1/2}\) for its monodromic square root in~\cite[\S2.1]{Dav}. For \(h_\Delta\) in \(k\) variables, let \(\VH_\Delta\) be its rational monodromic vanishing cohomology at the origin in Davison's normalization~\cite[\S2.4]{DavBos}. For the unshifted constant complex the normalizing factor is \(\mathbb L^{-k/2}\). Thus \(\VH_{A_1}\) is the tensor unit, and Thom--Sebastiani identifies the normalized objects before and after adding a nondegenerate square.

\noindent\begin{minipage}{\linewidth}
\begin{theorem}[The ADE types]\label{t:main}
For every nonzero \(\B\) there is an isomorphism \(\B\simeq\VH_\Delta\) of rational monodromic mixed Hodge structures. The type \(\Delta\) is the entry in column \(r\) of the row determined by \(\ell\) and, for \(\ell=3\), by \(n_1\). For an empty entry or for \(r>6\), one has \(\B=0\).
\end{theorem}
\begin{center}
\begin{tabular}{lcccccc}\toprule
Length or condition & \(r=1\)&2&3&4&5&6\\\midrule
\(\ell=1\)&\(A_{n_1}\)\\
\(\ell=2\)&\(D_{n_1}\)&\(A_{n_2}\)\\
\(\ell=3,\ n_1=6\)&\(E_6\)&\(A_3\)&\(A_1\)\\
\(\ell=3,\ n_1=7\)&\(E_7\)&\(A_{n_2}\)&\(A_1\)\\
\(\ell=4\)&\(E_6\)&\(D_5\)&\(A_2\)&\(A_1\)\\
\(\ell=5\)&\(E_8\)&\(D_6\)&\(A_4\)&\(A_2\)&\(A_1\)\\
\(\ell=6\)&\(E_6\)&\(E_6\)&\(D_4\)&\(A_3\)&\(A_2\)&\(A_1\)\\\bottomrule
\end{tabular}
\end{center}
\end{minipage}\par\medskip

The vector \((n_1,\ldots,n_\ell)\) determines the isomorphism class of \(\B\) in every rank. The last rank with nonzero invariant is \(\ell\)~\cite[\S1.3]{Dav}, \cite[Corollary 9.11]{BW}, and \(n_1\) distinguishes the two rows of length three. A single invariant need not determine even the order of monodromy. In rank three, lengths five and six both have \(n_3=4\). The corresponding types are \(A_4\) and \(D_4\), with normalized monodromies of orders ten and three, respectively.

Brown and Wemyss list the scalar ADE forms in every length~\cite[(9.E)]{BW}. In length two, van Garderen computed the rank-two class at Euler characteristic zero in the Grothendieck ring of monodromic mixed Hodge structures. His proof splits the two-matrix trace into a one-variable power and two nondegenerate quadratic pairs~\cite[Theorem A and proof of Lemma 5.17]{vG}. Davison records purity for this family in~\cite[Example 3.5]{ICM}.

Proposition~\ref{p:germs} compares a model potential with the geometric potential of the contraction. It gives a homeomorphism of their trace germs preserving the function value, and hence an isomorphism of their rational vanishing-cycle stalks with monodromy. In ranks one and two the matrix quotients are smooth for \(\ell\ge2\), so the stalk dimension gives the Milnor number of the isolated model trace. When \(n_r=1\), duality and the monodromic weight formula already identify \(\B\) with the tensor unit (Lemma~\ref{l:unit}). Together with the width model in length one, these arguments cover every rank in lengths at most three.

In Sections~\ref{s:glue} and~\ref{s:hitchin} we use the formal neighbourhood model of Brown and Wemyss~\cite[Corollary 9.6]{BW} to compare the matrix trace with Pavlakovi\'c's stable critical chart~\cite{Pav} over a common Hitchin base. Proposition~\ref{p:transport} applies whenever \(\ell\ge2\) and \(1\le r\le\ell\). We use it to determine the six higher-rank entries with \(n_r>1\),
\[
 (\ell,r)=(4,3),\ (5,3),\ (5,4),\ (6,3),\ (6,4),\ (6,5).
\]
The Hessian on the stable chart distinguishes the two entries with \(n_3=4\) (Lemma~\ref{l:rank-three}). Finally, Section~\ref{s:rigid} compares the Hodge filtrations along a pencil of traces. Each complex monodromy eigenspace of an ADE germ has a single Hodge type, so parallel transport along a chosen path identifies the endpoint filtrations.

\section{Topological comparison of matrix trace germs}\label{s:germs}
Fix positive integers \(b,r\). Let \(G=\GL_r(\C)\) act on the space \(V=\Mat_r(\C)^b\) of \(b\)-tuples of complex matrices by simultaneous conjugation. The affine quotient \(Z=V/\!/G=\operatorname{Spec}\C[V]^G\) has vertex \(o\), the image of the zero tuple. We also write \(0\) for \(o\). We use the same notation for an invariant trace on \(V\) and the induced function on \(Z\). Write \(\IC_Z\) for the rational intersection complex in perverse degree zero and \(\phi_f\) for perverse vanishing cycles.

Let \(\widehat R\) be the free algebra on \(x_1,\ldots,x_b\) completed in the ideal \(\mathfrak a=(x_1,\ldots,x_b)\). A potential is a series of cyclic words, an element of \(\widehat R\) modulo the closed linear span of commutators. Its order is the least word length with a nonzero coefficient. The cyclic derivative \(\partial^{\rm cyc}_j\) sends a word \(w\) to \(\sum_{w=u x_j v}vu\), summed over occurrences of \(x_j\). We write \(\Jac(W)\) for the quotient of \(\widehat R\) by the closed two-sided ideal generated by the cyclic derivatives of \(W\). An analytic potential admits a representative \(\sum_w c_w w\) with \(\sum_w |c_w|\rho^{|w|}<\infty\) for some \(\rho>0\), where \(|w|\) is the word length. For such a potential \(W\), matrix evaluation followed by the ordinary trace gives a holomorphic germ \(\tr W\) at \(o\)~\cite[Proposition 2.9]{Dav}.

\begin{samepage}
\begin{proposition}\label{p:germs}
Let \(W_1,W_2\) be analytic potentials of order at least three on the same \(b\) loops. If their completed Jacobi algebras are finite dimensional and isomorphic, then their traces on \(Z\) are topologically right equivalent by a pointed homeomorphism of germs \(\psi:(Z,o)\to(Z,o)\) satisfying \(\tr W_2\circ\psi=\tr W_1\). The induced isomorphism of rational vanishing-cycle stalks with coefficients in \(\IC_Z\) intertwines their monodromies.
\end{proposition}
\end{samepage}

Lemma~\ref{l:trace-ideals} identifies the gradient ideals on the matrix space after a change of coordinates. Lemma~\ref{l:trace-product} uses this equality to construct a flow on the zero level of the moment map. The flow descends to the quotient.

Equip \(V\) with the Hilbert--Schmidt metric and put \(K=\mathrm U(r)\). The zero level of its moment map is
\[
 L_0=\left\{(A_i)\in V:\ \sum_{i=1}^{b}[A_i,A_i^*]=0\right\},
\]
where \(A_i^*\) is the conjugate transpose and the brackets denote a commutator. For a holomorphic germ \(h\) on \(V\), let \(\partial h\) be the column of first derivatives in the matrix entries and \(J(h)\subset\OO_{V,0}\) the ideal they generate in the local analytic ring.

\begin{lemma}\label{l:trace-ideals}
Under the hypotheses of Proposition~\ref{p:germs}, there is a polynomial substitution in one potential that induces analytic changes of coordinates at the origin of \(V\) and the vertex of \(Z\). The resulting traces \(f,g\) on \(V\) satisfy \(J(f)=J(g)\), and the origin is isolated in the intersection of their common critical locus with \(L_0\).
\end{lemma}
\begin{proof}
The completed Jacobi algebras are local and have nilpotent radicals. We may therefore lift the images of the free generators under the given isomorphism to polynomials with zero constant term. Their linear parts form an invertible matrix, since the relations have order at least two. The substitution is therefore an automorphism of the completed free algebra. It induces the given isomorphism on the quotients and hence carries one defining ideal onto the other. The cyclic chain rule identifies the transported ideal with the cyclic derivative ideal of the substituted potential. Indeed, differentiating inside a substituted generator gives a substituted cyclic derivative of the original word multiplied on the left and right by words. This gives one inclusion of closed ideals. Applying the same argument to the inverse substitution gives the reverse inclusion.

On matrices the substitution gives an equivariant polynomial map with invertible differential at zero. To see that it induces a coordinate change on \(Z\), choose homogeneous generators of the invariant ring whose classes form a basis of the positive-degree ideal modulo its square. On this space the substitution is triangular with respect to matrix degree. The diagonal blocks are induced by the invertible linear substitution. In the corresponding minimal affine embedding of \(Z\), lift the images of the generators to ambient polynomials. The resulting ambient map has invertible differential at zero and carries the germ of \(Z\) into itself. Its image is a closed subgerm of equal dimension by the inverse function theorem. Since the invariant ring is normal, the analytic germ of \(Z\) is irreducible, so this subgerm is the whole germ.

Differentiating a trace with respect to the entries of a matrix variable gives the transpose of the evaluated cyclic derivative in that variable. Multiplication of a matrix on either side by another matrix leaves the entries of the product in the ideal generated by the entries of the original matrix. As ideals in the completed local ring of \(V\) are closed, equality of the cyclic derivative ideals gives equality of the completed gradient ideals. Faithful flatness of completion now gives \(J(f)=J(g)\) in \(\OO_{V,0}\).

By nilpotence of the radical, the cyclic derivative ideal contains a power of the arrow ideal. Evaluating on matrices and using faithful flatness again, we find that the entries of every word of that length lie in \(J(f)\). Hence every sufficiently long word in a critical tuple \((A_i)\) near zero vanishes. Let \(F^j\) be the span of the images of all words of length \(j\) acting on \(\C^r\). Then \(F^0=\C^r\), \(F^j=0\) for large \(j\), and \(A_iF^j\subset F^{j+1}\). Acting with weight \(j\) on complements of \(F^{j+1}\) in \(F^j\) defines a one-parameter subgroup whose conjugation takes the tuple to zero in the limit. A tuple on \(L_0\) has closed orbit by Kempf--Ness~\cite[\S4]{Hos}, so the only critical tuple on \(L_0\) near the origin is zero.
\end{proof}

\begin{lemma}\label{l:trace-product}
For the traces of Lemma~\ref{l:trace-ideals}, set \(f_t=(1-t)f+tg\). There is a Zariski open set \(\mathcal U\subset\A^1\) containing \(0\) and \(1\) over which the family of pointed trace germs on \(Z\) is locally topologically trivial in the analytic topology. The trivializations preserve both the vertex section and the value of \(f_t\).
\end{lemma}
\begin{proof}
Set \(I=J(f)=J(g)\), let \(\mm\) be the maximal ideal of \(\OO_{V,0}\), and choose a column \(u\) of minimal generators of \(I\). Write \(\partial f=A_fu\), \(\partial g=A_gu\) and \(A_t=(1-t)A_f+tA_g\), so that \(\partial f_t=A_tu\). Let \(\mathcal U\) consist of those \(t\) for which \(A_t(0)\) has full column rank. Equivalently, the entries of \(\partial f_t\) span \(I/\mm I\). The maximal minors are polynomials in \(t\) and the rank condition holds at \(0\) and \(1\), so \(\A^1\setminus\mathcal U\) is finite. For any \(t_0\in\mathcal U\), a maximal minor stays invertible on the product of a small closed disk about \(t_0\) and a closed ball about the origin in \(V\). There \(A_t\) has a bounded left inverse, which gives the uniform estimate
\begin{equation}\label{eq:gradient}
 \|\partial f\|+\|\partial g\|\le M\|\partial f_t\|.
\end{equation}
In particular, the critical locus of \(f_t\) near zero is independent of \(t\) in this disk.

Every holomorphic germ \(h\) vanishing at zero satisfies \(|h(z)|\le C\|z\|\|\partial h(z)\|\) near zero. Otherwise real analytic curve selection gives an arc \(z(s)\) along which \(\|z\|\|\partial h\|/|h|\) tends to zero. Let \(a\) and \(m\) be the vanishing orders of \(z(s)\) and \(h(z(s))\), respectively. Then \(\partial h(z(s))\) has order greater than \(m-a\), so the chain rule gives order greater than \(m-1\) for \((h\circ z)'\). This contradicts \(\operatorname{ord}_0(h\circ z)'=m-1\).

For \(t\) in the disk, take the segment \(\gamma(s)=t_0+s(t-t_0)\), \(0\le s\le1\). Off the common critical locus consider the time-dependent vector field
\[
 v_s(z)=-\gamma'(s)(g-f)(z)
    \frac{\overline{\partial f_{\gamma(s)}(z)}}{\|\partial f_{\gamma(s)}(z)\|^2}.
\]
The preceding inequality for \(h=f,g\), together with~\eqref{eq:gradient}, gives \(\|v_s(z)\|\le C'|t-t_0|\|z\|\) uniformly in the disk. Since \(d f_{\gamma(s)}(v_s)=-\gamma'(s)(g-f)\), the value of \(f_{\gamma(s)}\) is constant along each trajectory. The field is \(K\)-equivariant. Invariance of \(f_{\gamma(s)}\) under \(G\) makes its conjugate gradient, and hence \(v_s\), Hermitian-orthogonal to the complex orbit tangent. For an infinitesimal generator \(\eta\in\mathrm{Lie}(K)\), the corresponding orbit tangent is \(\eta\cdot z=([\eta,A_i])_i\). The gradient of its moment component is proportional to \(i(\eta\cdot z)\), so every moment component is constant along the flow.

A trajectory starting on \(L_0\) thus remains there. With \(c=C'|t-t_0|\), the radial bound gives \(e^{-c}\|z(0)\|\le\|z(s)\|\le e^c\|z(0)\|\). For sufficiently small \(z(0)\ne0\) the resulting closed annulus in \(L_0\) is compact and contains no critical point by Lemma~\ref{l:trace-ideals}. The flow therefore exists up to \(s=1\) and depends continuously on the initial point and on \(t\). The uniform bound extends the family continuously across zero, and reversing each segment gives the inverse. Affine Kempf--Ness identifies \(L_0/K\) with the underlying analytic space \(Z^{\rm an}\), so the flow descends to the required pointed trivializations.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p:germs}]
After the coordinate change of Lemma~\ref{l:trace-ideals}, transport along a path from \(0\) to \(1\) in the open set of Lemma~\ref{l:trace-product} gives a pointed homeomorphism of trace germs over the target. The homeomorphism identifies the rational intersection complexes by topological invariance. Functoriality of nearby and vanishing cycles over the target disk gives the isomorphism of stalks and intertwines their monodromy.
\end{proof}

We now apply Proposition~\ref{p:germs} to the BPS stalk. For \(\ell\ge2\) the minimal quiver has two loops. Choose an analytic geometric potential \(W\) of order at least three for \(\Acon\) as in~\cite[Proposition 4.9]{Dav}, and put \(Z_r=\Mat_r(\C)^2/\!/\GL_r\). In each dimension a diagonal matrix with distinct eigenvalues and a cyclic permutation matrix have no common nontrivial invariant subspace. The free two-loop quiver thus admits a simple representation in dimension \(r\), so the intersection complex in Davison's construction is \(\IC_{Z_r}\).

The completed Jacobi algebra is local. Its unique simple module is one-dimensional with both loops acting by zero, and its \(r\)-fold direct sum represents the vertex. The nilpotent summand is therefore supported at that point. Davison defines the BPS space using the dual of compactly supported cohomology. Verdier self-duality identifies it with ordinary cohomology, which for this summand is the stalk at the vertex~\cite[Proposition 2.11(2), Definition 3.5, Remark 3.6 and Definition 5.3]{Dav}. Accordingly, the rational comparisons below use the untwisted perverse stalk
\begin{equation}\label{eq:actual}
 \big(\phi_{\tr W}\IC_{Z_r}\big)_0 .
\end{equation}
The corresponding monodromic stalk with Davison's normalization is \(B_{C,r}\).

\section{The trace function on the Hitchin base}\label{s:glue}
Assume \(\ell\ge2\). To realize the model trace as a function on the Hitchin base, we use Brown and Wemyss's description of the formal neighbourhood~\cite[Corollary 9.6]{BW}. The completion of \(X\) along \(D\) is isomorphic to that of a threefold \(T\) along \(z=y=0\). The two affine charts of \(T\) are glued on \(a\ne0\) by
\begin{equation}\label{eq:glue}
 (a,z,y)\longmapsto
 \left(a^{-1},a^{-1}z,\,
       a^3 y+\sum_{i,j}\lambda_{ij}a^{2-j}z^{i+j-1}\right).
\end{equation}
Here \(i,j\ge0\), and the finitely many nonzero \(\lambda_{ij}\in\C\) have \(i+j\ge3\). The curve \(z=y=0\) is the copy of \(D\) in \(T\). Lemma~\ref{l:stable-fibre} uses the formal identification to transfer sheaf deformations. For the realization of the gluing, the proof of Corollary~9.6 invokes Theorem~1.1(1) of Brown and Wemyss's companion manuscript~\cite{BWc}. Classification by contraction algebras then identifies the given completed flop, and part~(2) of the companion theorem gives its length. Wemyss's ICM survey states the geometric realization and the classification by gluing data~\cite[Theorems 1.7 and 1.8]{WemICM}. Theorem~1.7 there cites the same companion manuscript, listed as forthcoming in~\cite{BW}.

Write \(\OO(k)=\OO_{\PP^1}(k)\). Projection onto the first two coordinates gives \(q:T\to S\), where \(S=\Tot_{\PP^1}\OO(1)\) has bundle projection \(\pi:S\to\PP^1\). On the second chart of \(S\) the coordinates are \(b=a^{-1}\) and \(w=a^{-1}z\). The local frames \(da\wedge dz\) and \(-db\wedge dw=a^{-3}da\wedge dz\) identify the linear part of the last transition in~\eqref{eq:glue} with that of \(\omega_S=\pi^*\OO(-3)\). Thus \(q\) is an \(\omega_S\)-torsor, whose restriction to the zero section of \(S\) is \(\Tot_{\PP^1}\OO(-3)\).

For \(d=i+j>0\), let \(N_{ij}=d^{-1}\sum_w w\) in the space of cyclic words, where the sum runs over all words with \(i\) letters \(x\) and \(j\) letters \(y\). The gluing coefficients give the necklace potential \(P=\sum_{i,j}\lambda_{ij}N_{ij}\). Brown and Wemyss identify \(\Jac(P)\) with the noncommutative deformation algebra of \(\OO_D\) in \(T\)~\cite[Corollary 1.2]{BWd}. The deformation functor depends only on the formal neighbourhood, and on \(X\) it is represented by \(\Acon\)~\cite[Theorem 4.8]{Dav}. Hence \(\Jac(P)\cong\Acon\cong\Jac(W)\). By Proposition~\ref{p:germs}, the stalk \((\phi_{\tr P}\IC_{Z_r})_0\) has the same monodromy representation as~\eqref{eq:actual}. The compatibility of oriented critical structures is discussed in~\cite[\S5.2, footnote 4]{Dav}.

Let \(M_m\) be the coarse moduli space of semistable \(\OO(1)\)-valued Higgs bundles \((E,\theta)\) on \(\PP^1\), where \(E\) has rank \(r\) and Euler characteristic \(m=\deg(E)+r\), and \(\theta:E\to E\otimes\OO(1)\). The spectral construction identifies these pairs with pure, compactly supported sheaves on \(S\), with stability taken with respect to \(\pi^*\OO(1)\). The Hitchin map is
\[
 h_m:M_m\longrightarrow H_r=\bigoplus_{k=1}^r H^0(\PP^1,\OO(k)).
\]
It records the coefficients of \(\det(zI-\theta)\), where \(I\) is the identity matrix and \(z\) is the fibre coordinate. For \(\alpha\in H_r\), let \(p_d(\alpha)\in H^0(\PP^1,\OO(d))\) be the \(d\)-th power sum of the roots of the corresponding monic polynomial. Newton's identities make \(p_d\) polynomial in \(\alpha\), and \(p_d(h_m(E,\theta))=\tr(\theta^d)\).

\begin{lemma}\label{l:trace}
The torsor determines a function \(\ft:H_r\to\A^1\) independent of \(m\). With a common choice of sign for the torsor class, the germ of \((M_0,\ft\circ h_0)\) at \(p_0=(\OO(-1)^r,0)\) is isomorphic to the germ of \((Z_r,\tr P)\) at zero.
\end{lemma}
\begin{proof}
The torsor class lies in \(H^1(S,\omega_S)\). Since
\[
 \pi_*\omega_S=\bigoplus_{d\ge1}\omega_{\PP^1}\otimes\OO(-d),
\]
the coefficient of \(z^{d-1}\) in the torsor class defines by Serre duality a functional \(c_d\) on \(H^0(\PP^1,\OO(d))\). The function on \(M_m\) associated with the torsor is \(\sum_{d\ge1} c_d(\tr(\theta^d))/d\) by~\cite[Lemma 3.1, Corollary 3.3 and Remark 3.5]{Pav}. In the frame \(da\wedge dz\), the \((i,j)\)-term of the torsor translation in~\eqref{eq:glue} is \(\lambda_{ij}a^{-j-1}z^{i+j-1}\). We choose the order of the \v Cech difference so that this term pairs with a polynomial section \(u(a)\) by
\[
 \lambda_{ij}\operatorname{Res}_{a=0}\!\big(a^{-j-1}u(a)\,da\big)
 =\lambda_{ij}[a^j]u(a),
\]
where \([a^j]\) denotes coefficient extraction. The function on \(M_m\) is therefore the pullback of
\[
 \ft(\alpha)=\sum_{i+j\ge3}\frac{\lambda_{ij}}{i+j}\,[a^j]p_{i+j}(\alpha)(a).
\]

It remains to identify the trace on the balanced locus \(E\cong\OO(-1)^r\). Its Higgs fields have the form \(A+aB\), and each pair is semistable because its underlying bundle is semistable. For an invariant subbundle of rank \(k\) and the same slope, all summands in its splitting on \(\PP^1\) have degree at most \(-1\) and their degrees sum to \(-k\). Thus the subbundle is \(\OO(-1)^k\), its inclusion is a constant matrix, and the quotient is balanced. Conversely, every extension of balanced bundles is balanced since \(H^1(\PP^1,\OO)=0\). Balancedness is consequently invariant under S-equivalence.

In degree \(-r\), balancedness is equivalent to the open condition \(H^0(E)=0\). In a balanced family over a base, cohomology and base change identify \(E(1)\) with the pullback of its rank-\(r\) bundle of sections. Choosing a frame presents this saturated open substack as the quotient of the space of matrix pairs by simultaneous conjugation. Its coarse moduli space is the open chart \(Z_r\subset M_0\), with vertex \(p_0\). On this chart
\[
 \frac{1}{i+j}[a^j]\tr\!\big((A+aB)^{i+j}\big)=\tr N_{ij}(A,B).
\]
Summing over the gluing coefficients gives \(\ft\circ h_0=\tr P\). With the opposite \v Cech convention the pullback is \(-\tr P\), obtained by multiplication by \(-1\) on the target.
\end{proof}

\section{Comparison on the central Hitchin fibres}\label{s:hitchin}
Fix \(\ell\ge2\) and \(1\le r\le\ell\). Put \(F_m=\ft\circ h_m\) and \(K_m=\phi_{F_m}\IC_{M_m}\), with its vanishing-cycle monodromy. By Lemma~\ref{l:trace}, the balanced stalk \((K_0)_{p_0}\) is the stalk of the matrix trace \(\tr P\). The direct-image theorem compares the hypercohomology of the two entire central fibres. To recover the balanced stalk, we show that the stable fibre contributes a single critical stalk and that the balanced stalk is a direct summand of the same dimension on the other fibre.

The Hitchin maps \(h_m\) are proper. Indeed, \(S\) identifies with \(\PP^2\setminus\{p\}\), with \(p=[0:0:1]\) and \(\pi\) the projection from \(p\). Each plane curve of degree \(r\) avoiding \(p\) has a unique defining equation monic in the last homogeneous coordinate. Its remaining coefficients identify this open subset of the linear system with \(H_r\). For sheaves on these curves, \(\OO_{\PP^2}(1)|_S=\pi^*\OO(1)\) gives the same Hilbert polynomial and stability on both surfaces. Projection to \(\PP^1\) is finite on the support, and the pushforward of a pure sheaf is torsion-free, hence a vector bundle. Thus \(h_m\) is the base change to \(H_r\) of the projective support map for semistable sheaves of class \(r[\text{line}]\) on \(\PP^2\).

\begin{lemma}\label{l:stable-fibre}
The fibre \(h_1^{-1}(0)\) contains a unique critical point \(p_1\) of \(F_1\). This critical point is isolated on the smooth space \(M_1\) and has Milnor number \(\nr\).
\end{lemma}
\begin{proof}
Every semistable sheaf of Hilbert polynomial \(rk+1\) is stable since \(r\) and \(1\) are coprime. For the corresponding sheaf \(E'\) on \(\PP^2\), stability and Serre duality give \(\operatorname{Ext}^2(E',E')=\operatorname{Hom}(E',E'(-3))^\vee=0\). Thus \(M_1\) is smooth. Stable sheaves have only scalar automorphisms, so their stack is a \(\C^*\)-gerbe over \(M_1\). Étale locally it is \(U\times B\C^*\), with \(B\C^*\) the classifying stack of the scalar group. The function is pulled back from \(F_1|_U\), and its differential on the smooth atlas \(U\) cuts out the classical critical stack \(\operatorname{Crit}(F_1|_U)\times B\C^*\). Since \(1>2g(\PP^1)-2=-2\), Pavlakovi\'c's degree hypothesis holds. The critical-stack equivalence identifies this stack locally with that of semistable sheaves on \(T\), with the map to the surface moduli stack given by \(q_*\)~\cite[Proposition 3.4 and Lemma 4.4]{Pav}.

Over \(0\in H_r\), the reduced spectral curve is the zero section of \(S\). A compact irreducible curve in \(T\) over this section lies in \(\Tot\OO(-3)\). Its projection to \(\PP^1\) is nonconstant since the affine-line fibres contain no complete curves. The induced map from its normalization to \(\PP^1\) is finite. The lift to \(\Tot\OO(-3)\) is a section of the pulled-back line bundle of negative degree, hence vanishes. Every critical sheaf over \(0\) is therefore supported set-theoretically on \(D\).

Let \(C_r\subset X\) be Katz's multiplicity-\(r\) thickening of \(D\). On the proper transform \(\bar S\) of a general hyperplane section of \(Y\) through the image of \(D\), it is defined by the saturation of \(\mathcal I_{D,\bar S}^{\,r}\), equivalently the \(r\)-th symbolic power of the ideal of \(D\)~\cite[\S3.1, Lemma 3.2]{Katz}. Use the same notation for \(C_r\) under the formal identification with \(T\). For a polarization \(L\), any nonzero subsheaf \(G\) of a pure sheaf supported on \(D\) has cycle \(k[D]\) for some \(k>0\) and slope \(\chi(G)/(k\deg(L|_D))\). Stability is therefore preserved under the formal identification. By~\cite[proof of Proposition 3.3]{Katz}, \(\OO_{C_r}\) is the unique stable sheaf supported there with cycle \(r[D]\) and Euler characteristic one. The fibre coordinate on \(S\) acts nilpotently on the rank-\(r\) bundle \(\pi_*q_*\OO_{C_r}\), so the characteristic polynomial is \(z^r\). Hence \(p_1=[q_*\OO_{C_r}]\) is the unique critical point over \(0\).

To compute the full local deformation ring, take a local Artin \(\C\)-algebra \(A\) with maximal ideal \(\mm_A\), and write \(\mathcal I_D\) for the ideal of \(D\) in either threefold. If \(\mathcal I_D^e\) annihilates the special fibre of an \(A\)-flat deformation \(\mathcal F\), then \(\mathcal I_D^e\mathcal F\subset\mm_A\mathcal F\). Thus \(\mm_A^k=0\) implies \(\mathcal I_D^{ek}\mathcal F=0\). The formal identification consequently transports every Artin deformation on a finite thickening of \(D\), allowing the Hitchin parameter to vary. Every line bundle on \(\operatorname{Spec}A\) is trivial. After rigidifying the scalar automorphisms in the local gerbe, these deformations identify the completed local ring of \(\operatorname{Crit}(F_1)\) at \(p_1\) with the completed local ring of Katz's sheaf moduli space. The latter has length \(\nr\) by~\cite[Theorem 4.6]{Dav}. Since \(M_1\) is smooth, this ring is the quotient of \(\widehat{\OO}_{M_1,p_1}\) by the first derivatives of \(F_1\). Its finite length shows that \(p_1\) is isolated and that its Milnor number is \(\nr\).
\end{proof}

\begin{lemma}\label{l:balanced-summand}
Near \(p_0\) in \(M_0\), the complex \(K_0\) is supported on \(\{p_0\}\). Restriction from \(h_0^{-1}(0)\) to \(p_0\) projects its hypercohomology onto a monodromy-stable direct summand of total dimension \(\nr\).
\end{lemma}
\begin{proof}
Consider first the trace \(f\) of any analytic potential of order at least three on the two-loop quiver with finite-dimensional completed Jacobi algebra. On the space of matrix pairs, Lemma~\ref{l:trace-ideals} applied with the identity substitution gives \(df\ne0\) on \(L_0\setminus\{0\}\) near zero. Consider the vector fields
\[
 w=\frac{\overline{\partial f}}{\|\partial f\|^2},\qquad iw.
\]
They are \(K=\mathrm U(r)\)-equivariant and preserve the moment map, since \(df\) annihilates the tangent spaces to the complex orbits. Their flows lift translations in the real and imaginary directions of the target. Near a compact \(K\)-orbit of \(L_0\cap f^{-1}(0)\) in this punctured neighbourhood, both flows exist for uniformly small times. Starting on \(L_0\cap f^{-1}(0)\) and following the flows in succession gives a local product over a disk. The inverse follows the two flows in reverse order for negative times. The product descends through \(L_0/K\cong Z_r^{\rm an}\), where \(f\) becomes projection to the disk. The intersection complex is constant along that factor, so \(\phi_f\IC_{Z_r}\) vanishes on a punctured neighbourhood of the vertex.

Apply this to \(f=\tr P\) on the balanced chart. If \((K_0)_{p_0}\ne0\), the point \(p_0\) is both open and closed in the support on the central fibre. Its stalk therefore splits off from the fibre hypercohomology, with projection given by restriction to \(p_0\). This projection commutes with monodromy. By Lemma~\ref{l:trace} and Proposition~\ref{p:germs}, the total dimension of the stalk equals that of~\eqref{eq:actual}, namely \(\nr\).
\end{proof}

\begin{proposition}\label{p:transport}
For \(\ell\ge2\) and \(1\le r\le\ell\), the monodromy representation on the stalk~\eqref{eq:actual} is isomorphic to that on the vanishing cohomology of \(F_1\) at \(p_1\). The critical point is isolated on the smooth space \(M_1\) and has Milnor number \(\nr\).
\end{proposition}
\begin{proof}
The class \(r[\text{line}]\) is ample on the toric del Pezzo surface \(\PP^2\), so Maulik and Shen's direct-image theorem in mixed Hodge modules applies at both Euler characteristics~\cite[Theorem 0.4, case (A)]{MS}. On rational realization, restriction to \(H_r\) gives \(Rh_{0,*}\IC_{M_0}\simeq Rh_{1,*}\IC_{M_1}\). Applying \(\phi_{\ft}\) and using proper pushforward yields
\begin{equation}\label{eq:transport}
 Rh_{0,*}K_0 \ \simeq\
 \phi_{\ft}Rh_{0,*}\IC_{M_0}\ \simeq\
 \phi_{\ft}Rh_{1,*}\IC_{M_1}\ \simeq\
 Rh_{1,*}K_1 .
\end{equation}
These isomorphisms commute with the deck transformation on nearby cycles and hence with vanishing-cycle monodromy, as in~\cite[proof of Theorem 4.12]{Pav}.

Proper base change at \(0\in H_r\) identifies the hypercohomology of \(K_0\) on \(h_0^{-1}(0)\) with that of \(K_1\) on \(h_1^{-1}(0)\). By Lemma~\ref{l:stable-fibre} only \((K_1)_{p_1}\) contributes on the stable fibre, so both hypercohomologies have total dimension \(\nr\). By Lemma~\ref{l:balanced-summand}, restriction from \(h_0^{-1}(0)\) to \(p_0\) is a monodromy-equivariant split surjection onto a stalk of the same dimension. It is therefore an isomorphism. Lemma~\ref{l:trace} and Proposition~\ref{p:germs} identify the monodromy on \((K_0)_{p_0}\) with that on~\eqref{eq:actual}.
\end{proof}

\section{ADE types and weight purity}\label{s:finish}
We compute the ADE types on the matrix quotients in ranks one and two, and on the stable chart of Proposition~\ref{p:transport} for the higher-rank entries with \(n_r>1\). We first record the consequences of a small Milnor number.

\begin{lemma}\label{l:small}
Let \(\mu\) be the Milnor number of an isolated complex hypersurface critical point. If \(\mu\le6\), the monodromy on its vanishing cohomology has finite order. If \(\mu\le3\), the germ has type \(A_\mu\).
\end{lemma}
\begin{proof}
Split off the nondegenerate quadratic variables, leaving \(c\) residual variables. The residual partial derivatives have order at least two, so their quadratic parts impose at most \(c\) relations among the \(\binom{c+1}{2}\) quadratic monomials. Counting the constant, linear and surviving quadratic terms gives \(\mu\ge 1+\binom{c+1}{2}\). Thus \(\mu\le6\) forces \(c\le2\). If \(c=2\), the two derivatives have intersection multiplicity at least four. Hence \(\mu\le3\) gives either a Morse germ or a one-variable power of exponent \(\mu+1\) up to suspension, in both cases of type \(A_\mu\).

Suppose \(c=2\) and \(\mu\le6\). A plane germ of order at least four has Milnor number at least nine by the intersection bound for its derivatives. The residual germ therefore has a nonzero cubic jet, and the plane singularity classification in this range gives type \(D\) or \(E\)~\cite[I, \S2.4, Theorems 2.51 and 2.53]{GLS}. Each resulting ADE germ, with its quadratic summands, is right equivalent to a weighted homogeneous germ of degree \(d\) with positive integral weights \(w_i\). A turn about zero in the target acts by \(z_i\mapsto e^{2\pi i w_i/d}z_i\), whose \(d\)-th power is the identity.
\end{proof}

\subsection{Scalar and two-matrix traces}\label{s:other}
In length one, only rank one contributes. For width \(d\ge2\) the potential is \(z^{d+1}\), of type \(A_d\) with \(d=n_1\)~\cite[\S1.3 and Example 3.13]{Dav}. At width one the zero function in zero variables gives the normalized Morse object \(\VH_{A_1}\).

For \(\ell\ge2\), choose a polynomial two-loop potential \(P'\) with completed Jacobi algebra \(\Acon\) from~\cite[Corollary 9.4]{BW}. We use this model in ranks one and two. Its trace is topologically right equivalent to the geometric trace by Proposition~\ref{p:germs}. In \(P'\) a term \(x^d\) denotes the ordinary cyclic word. The necklace potential \(P\) of Section~\ref{s:glue}, used for the higher-rank calculations, has \(N_{d,0}=x^d/d\).

The scalar germs for \(P'\) are those listed by Brown and Wemyss~\cite[\S9.5, (9.E)]{BW}.
\[
\begin{array}{c|c}
\ell & \text{scalar germ}\\\hline
2 & x^2y+y^{k+1}\quad(k\ge2)\\
3 & x^3+y^4\ \text{or}\ x^3+xy^3\\
4,6 & x^3+y^4\\
5 & x^3+y^5 .
\end{array}
\]
Indeed, the cyclic derivatives in rank one become ordinary partial derivatives. The abelianization of the completed Jacobi algebra is thus the completed Milnor algebra of the scalar germ. By~\cite[(9.E)]{BW} it is isomorphic to the Milnor algebra of the indicated weighted homogeneous germ. Both algebras are finite dimensional and hence equal to their completions. Since the two germs have the same ambient dimension and one is weighted homogeneous, the algebra isomorphism gives analytic right equivalence~\cite[I, Theorem 2.29(1)]{GLS}. On \(Z_1=\A^2\), the Milnor number of an isolated germ equals the dimension of its vanishing-cycle stalk, which is \(n_1\) by Proposition~\ref{p:germs}, \eqref{eq:actual} and Davison's Theorem~A. The four rows thus give types \(D_{n_1}\), \(E_6\) or \(E_7\), \(E_6\), and \(E_8\), respectively.

For the rank-two calculation write the matrices as \(X=aI+U,\ Y=bI+V\), where \(U,V\) are traceless, and set \(\tau=\tr/2\). The quotient \(Z_2\cong\A^5\) has polynomial coordinates \(a,b,u=\tau(U^2),v=\tau(UV),w=\tau(V^2)\)~\cite[Lemma 5.15]{vG}. Cayley--Hamilton for \(U+sV\), with \(s\) an indeterminate, gives
\[
 (U+sV)^2=(u+2sv+s^2w)I .
\]
The matrix degrees of \(a,b,u,v,w\) are \(1,1,2,2,2\), respectively. In particular, words of length greater than four make no contribution to the Hessian of the half-trace \(F=\tau(P'(X,Y))\).

\begin{proposition}\label{p:low}
The rank-two trace germ of \(P'\) has type \(A_{n_2}\) in lengths two and three and types \(D_5,D_6,E_6\) in lengths four, five and six, respectively. In ranks one and two the normalized monodromy is semisimple.
\end{proposition}
\begin{proof}
Since \(P'\) has order at least three, \(F\) has no linear term in the quotient coordinates. Every critical point of \(F\) lifts by Kempf--Ness to a representative on \(L_0\), which can be chosen near the zero pair when the point is near the vertex. By the chain rule this representative is critical for the matrix trace. Applying Lemma~\ref{l:trace-ideals} to \(P'\) with the identity substitution shows that the representative is zero. Thus \(F\) has an isolated critical point at the vertex. Multiplication by \(2\) gives the full trace and preserves the Milnor number. The Milnor number formula on the smooth quotient \(Z_2\) gives
\[
 \mu(\tr P',0)
 =\dim H^0\!\left((\phi_{\tr P'}\IC_{Z_2})_0\right)
 =\dim B_{C,2}=n_2 .
\]
The middle equality follows from Proposition~\ref{p:germs} and~\eqref{eq:actual}, since normalization preserves total dimension. The last equality is Davison's Theorem~A~\cite{Dav}. Alternatively, Propositions~\ref{p:germs} and~\ref{p:transport} identify this trace stalk with the vanishing cohomology of the stable chart, which also gives \(\mu(\tr P',0)=n_2\).

\emph{Lengths two and three.} In length two take \(P'=x^2y+y^{2n}+\varepsilon y^{2m-1}\), with \(2\le m\le 2n-1\) and \(\varepsilon\in\{0,1\}\)~\cite[Corollary 9.4]{BW}. Up to \(x\mapsto ix\) and an overall sign, this is van Garderen's model with parameters \((n,m-1)\) for \(\varepsilon=1\) and \((n,\infty)\) for \(\varepsilon=0\). We use his splitting~\cite[proof of Lemma 5.17]{vG}. At \(b=0\), the identities \(V^2=wI\) and \(\tau(V)=0\) give \(\tau(Y^{2n}+\varepsilon Y^{2m-1})=w^n\). Thus the half-trace of these pure powers is \(w^n+bQ(b,w)\), where \(Q\) is a polynomial with \(Q(0,0)=0\). Since \(\tau(X^2Y)=a^2b+bu+2av\), we have
\[
 F=b\bigl(u+a^2+Q(b,w)\bigr)+2av+w^n .
\]
Taking \(u+a^2+Q(b,w)\) as a coordinate splits off two nondegenerate pairs and leaves \(w^n\), of type \(A_{n-1}\). In particular \(n_2=n-1\).

In length three take \(P'=x^3+xy^3+y^n+y^{n+1}q(y)\), with \(n\ge4\) and \(q\in\C[y]\). For \(n=4\) the scalar type is \(E_6\) and \(n_2=3\)~\cite[Corollary 9.11]{BW}, so Lemma~\ref{l:small} gives rank-two type \(A_3\). For \(n>4\) the scalar type is \(E_7\)~\cite[(9.E)]{BW}. In this case the quadratic part of \(F\) is \(3au+vw\), since
\[
 \tau(XY^3)=a(b^3+3bw)+v(3b^2+w).
\]
The Hessian has rank four. Splitting off the two nondegenerate pairs leaves a one-variable germ of Milnor number \(n_2\), hence of type \(A_{n_2}\).

\emph{Lengths four to six.} The rank-two Milnor numbers in these lengths are \(5,6,6\), respectively~\cite[Corollary 9.11]{BW}. In length four the terms \(x^3+y^4\) give quadratic part \(3au+w^2\) and Hessian kernel with coordinates \(b,v\). Corank two and Milnor number five give type \(D_5\).

In lengths five and six we distinguish \(D_6\) from \(E_6\) by the cubic part on the Hessian kernel. Indeed, write \((x,y)\) for linear coordinates with \(y\) on the kernel and quadratic part nondegenerate in \(x\). Solving \(\partial_x F=0\) gives \(x=\psi(y)\) of order at least two. Hence the cubic part of the residual germ \(F(\psi(y),y)\) is the restriction of the cubic part of \(F\) to the kernel.

In length five the model begins with \(x^3+N_{2,2}+y^5\), where \(N_{2,2}=x^2y^2+xyxy/2\) as a cyclic word. The only possible additional terms of length six are multiples of \(xy^5\) and \(y^6\). The quadratic part of \(F\) is \(3au+uw/2+v^2\), with kernel \(u=v=0,\ a=-w/6\). There, \(y^5\) contributes \(5bw^2\) to the cubic part, and \(x^3\) contributes a multiple of \(w^3\). The half-trace of \(N_{2,2}\) at \(u=v=0\) is \(3a^2(b^2+w)/2\), so its cubic contribution on the kernel is also a multiple of \(w^3\). By matrix degree a word of length six can contribute to the cubic only through the degree-two coordinates \(u,v,w\), of which only \(w\) survives on the kernel. Longer words contribute nothing. The residual cubic therefore has the form \(w^2(5b+\kappa w)\) for some \(\kappa\in\C\). Its double and simple tangent lines give type \(D_6\) at Milnor number six.

In length six the quadratic part is again \(3au+w^2\). The terms \(x^3+y^4\) give no cubic term on the kernel with coordinates \(b,v\). The remaining terms of length at most six are \(N_{3,3}+\lambda N_{2,4}\), with \(\lambda\ne0\). By matrix degree, only \(v^3\) can occur in their restriction to the kernel at cubic order. Its bidegree in the two matrix variables is \((3,3)\), so \(N_{2,4}\) contributes zero. On the kernel \((U+sV)^2=2svI\), and the coefficient of \(s^3\) in \(\tau((U+sV)^6)/6=(2sv)^3/6\) is a nonzero multiple of \(v^3\). This is the contribution of \(N_{3,3}\). Its triple tangent line gives type \(E_6\) at Milnor number six.

Each half-trace is thus right equivalent to a weighted homogeneous germ. A weighted dilation absorbs the scalar \(2\), so the full trace has the same type. The scalar and rank-two trace monodromies have finite order and remain semisimple after normalization.
\end{proof}

\subsection{The higher-rank stable chart}\label{s:cubic}
For lengths three through six, the vectors \((n_3,\ldots,n_\ell)\) are \((1)\), \((2,1)\), \((4,2,1)\) and \((4,3,2,1)\), respectively~\cite[Corollary 9.11]{BW}. Lemma~\ref{l:unit} below treats the one-dimensional spaces. For the six entries with \(n_r>1\), Lemma~\ref{l:stable-fibre} gives an isolated critical point of Milnor number \(n_r\) on the stable moduli space. Lemma~\ref{l:small} gives type \(A_{n_r}\) when \(n_r=2\) or \(3\). The points for \((\ell,r)=(5,3),(6,3)\) both have Milnor number four and lie on ten-dimensional charts. We distinguish them by the rank of the quadratic part.

\begin{lemma}\label{l:rank-three}
At rank three, the stable critical point has type \(A_4\) in length five and \(D_4\) in length six.
\end{lemma}
\begin{proof}
Over the monic open subset of the linear system of plane cubics, the rank-three stable moduli space is the universal cubic with its projection to the linear system~\cite[Theorem 5.1]{Yuan}. In an affine coordinate \(s\) on \(\PP^1\), the spectral polynomial is
\[
 z^3+A(s)z^2+B(s)z+C(s),
 \qquad \deg A\le1,\quad\deg B\le2,\quad\deg C\le3 .
\]
Write \(A_i,B_i,C_i\) for the coefficients of \(s^i\). The marked point \((u,v)\) satisfies \(v^3+A(u)v^2+B(u)v+C(u)=0\), which eliminates \(C_0\) near the triple line marked at the origin.

Use the gluing coefficients of~\cite[Corollary 9.6]{BW} in \(P\). By Newton's power-sum identity, the term \(\lambda_{d-j,j}N_{d-j,j}\) contributes \(\lambda_{d-j,j}\) times
\begin{equation}\label{e:log}
 [s^jt^d]\bigl\{-\log(1+A(s)t+B(s)t^2+C(s)t^3)\bigr\},
\end{equation}
where \(t\) is formal and brackets denote coefficient extraction. The factor \(1/d\) in \(N_{d-j,j}\) accounts for the logarithm. For both lengths the cubic term of \(P\) gives the linear term \(-C_0\) on the base. Its pullback has zero differential at the marked triple line by the incidence equation. All higher terms of \(P\) have no linear contribution by~\eqref{e:log}. We have thus located the unique critical point over zero, of Milnor number \(n_3=4\) by Lemma~\ref{l:stable-fibre}.

In the ten local coordinates the incidence equation gives \(C_0=-B_0v-C_1u+O(3)\), where \(O(3)\) denotes terms of ordinary order at least three. For \(d=3\) the resulting quadratic terms are \(B_0(v+A_0)+C_1u\). For \(d=4,5,6\), they come from \(AC+B^2/2\), \(BC\) and \(C^2/2\), respectively, with \(C_0\) set to zero. Higher values of \(d\) give no quadratic terms. The variables \(u,v\) appear only in the two pairs \(C_1u\) and \(B_0(v+A_0)\). Linear changes of \(u\) and \(v+A_0\) absorb every other quadratic term involving \(C_1\) or \(B_0\). Splitting off these pairs leaves the restriction \(B_0=C_1=0\) on the six coordinates \(A_0,A_1,B_1,B_2,C_2,C_3\).

In length five the indices that can contribute are \((4,2)\), \((5,5)\), \((6,5)\) and \((6,6)\). Write \(p,q\in\C\) for the last two coefficients. In length six the \((6,3)\)-term gives \([s^3](C^2/2)=C_0C_3+C_1C_2\). Since \(C_0\) has order at least two, only \(C_1C_2\) contributes to the quadratic part, and it vanishes on \(C_1=0\). The residual form thus comes from \((4,4)\) and \((6,4)\), the latter with coefficient \(\lambda\ne0\)~\cite[(9.B) and Corollary 9.6]{BW}. By~\eqref{e:log} the two residual quadratic forms are
\begin{align*}
 q_5 &= A_0 C_2+\tfrac12 B_1^2+B_2 C_3
                 +p C_2 C_3+\tfrac q2 C_3^2,\\
 q_6 &= A_1 C_3+\tfrac12 B_2^2+\tfrac{\lambda}{2} C_2^2 .
\end{align*}
Taking \(B_2+pC_2+(q/2)C_3\) as a coordinate in \(q_5\) exhibits two pairs and a square, of total rank five. The pair and two squares in \(q_6\) have total rank four. Restoring the two common pairs gives full Hessian ranks nine and eight in lengths five and six, respectively.

The corank-one germ in length five has type \(A_4\). In length six the two derivatives of the residual plane germ have intersection multiplicity four. Both must have order two and their initial forms must be coprime. The residual cubic therefore has three distinct linear factors, giving type \(D_4\)~\cite[I, \S2.4]{GLS}.
\end{proof}

\subsection{Weight purity}
\begin{lemma}\label{l:unit}
If \(\nr=1\), then \(B_{C,r}\simeq\VH_{A_1}\) as a rational monodromic mixed Hodge structure.
\end{lemma}
\begin{proof}
By~\cite[Theorem A]{Dav}, \(B_{C,r}\) is a line in cohomological degree zero and is Verdier self-dual. Its weight filtration has a single nonzero graded piece. Duality negates the weight, so its monodromic weight is zero. The monodromy of the corresponding rank-one rational variation on \(\Gm=\A^1\setminus\{0\}\) is quasi-unipotent, hence acts by \(1\) or \(-1\). In the latter case~\cite[Proposition 2.5]{Dav} gives weight \(-1\) on the underlying rational Hodge line. By Hodge symmetry such a line has type \((p,p)\) and hence even weight. Monodromy therefore acts by \(1\), and the same proposition gives ordinary weight zero. The variation is the constant rational line of type \((0,0)\), which corresponds to the tensor unit \(\VH_{A_1}\) under the equivalence of~\cite[\S2.2]{Dav}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We have \(1\le\ell\le6\) and \(n_r=0\) for \(r>\ell\)~\cite[\S1.3]{Dav}. Davison's dimension theorem gives \(B_{C,r}=0\) whenever \(n_r=0\), and Lemma~\ref{l:unit} gives the pure tensor unit whenever \(n_r=1\).

Suppose \(n_r>1\). In length one the one-variable model has an isolated critical point and finite monodromy. In ranks one and two for \(\ell\ge2\), the model traces of Section~\ref{s:other} also have isolated critical points and finite monodromy. The pointed right equivalence of Proposition~\ref{p:germs} then gives point support for the geometric vanishing cycles near the vertex and finite monodromy on the stalk. In the six higher-rank cases of Section~\ref{s:cubic}, Proposition~\ref{p:transport} and Lemma~\ref{l:small} give finite stalk monodromy, while Lemma~\ref{l:balanced-summand} and Proposition~\ref{p:germs} give point support.

A perverse sheaf supported at the vertex is determined by its stalk, together with the action of monodromy. The logarithm of the unipotent part therefore vanishes on the entire local vanishing-cycle object. On each monodromy summand its monodromy weight filtration is concentrated at the centre, which gives weight zero in Davison's monodromic normalization~\cite[\S1.3, Remark 2.1 and Definition 5.6]{Dav}. Thus \(B_{C,r}\) is pure of weight zero and its weight polynomial is \(n_r\).
\end{proof}

\section{Recovering the Hodge filtration}\label{s:rigid}

We now lift the rational comparison of Proposition~\ref{p:germs} to one of monodromic mixed Hodge structures. For \(\ell\ge2\) and \(r=1,2\), we compare \(\tr P'\) directly with the geometric trace \(\tr W\). For the six higher-rank entries we first compare the stable chart with \(\tr P\) over the punctured line. The pencil of Section~\ref{s:germs} then connects the model trace to \(\tr W\).

\subsection{Vanishing cycles over the punctured line}

Let \(f\) be a holomorphic function germ on \(Z\) with \(f(o)=0\). Write \(\xi\) for the coordinate on \(\Gm\), and let \(s_o:\Gm\to Z\times\Gm\) send \(\xi\) to \((o,\xi)\). Let \(\IC_Z^H\) denote the untwisted intersection Hodge module with underlying perverse sheaf \(\IC_Z\). We write \(\phi\) for perverse vanishing cycles in either category and set
\[
 \mathcal H(f,o)=s_o^*\phi_{f/\xi}
       \bigl(\IC_Z^H\boxtimes\Q^H_{\Gm}[1]\bigr).
\]
Here \(\boxtimes\) is the external product and \(\Q^H_{\Gm}[1]\) is the perverse Hodge module of the constant variation. For \(d=\dim Z\) and \(j:\Gm\hookrightarrow\A^1\), Davison's normalized monodromic stalk is represented by \(j_!\mathcal H(f,o)\otimes\mathbb L^{-d/2}[-d]\)~\cite[\S\S2.1--2.2]{Dav}, \cite[\S2.4, before (2.6)]{DavBos}. On \(\mathcal H(f,o)\) itself we use ordinary vanishing-cycle monodromy.

\begin{lemma}\label{l:hodge-hitchin}
In the setting of Proposition~\ref{p:transport}, there is an isomorphism \(\mathcal H(\tr P,0)\simeq\mathcal H(F_1,p_1)\) in the derived category of mixed Hodge modules on \(\Gm\), compatible with ordinary vanishing-cycle monodromy. The two stalks have the same normalization.
\end{lemma}
\begin{proof}
Take the external product of Maulik and Shen's direct-image isomorphism~\cite[Theorem 0.4(A)]{MS} with \(\Q^H_{\Gm}[1]\). Apply \(\phi_{\ft/\xi}\) and restrict to \(\{0\}\times\Gm\) in the product of the Hitchin base with \(\Gm\). Vanishing cycles commute with proper pushforward. Proper base change thus gives~\eqref{eq:transport} on the two central fibres with coefficients in mixed Hodge modules over \(\Gm\). The isomorphism commutes with monodromy by functoriality.

For \(m=0,1\), consider the restriction from the central fibre to \(p_m\times\Gm\). On a disk in \(\Gm\), a choice of \(\log\xi\) identifies the exponential covers for \(F_m/\xi\) and \(F_m\) by translation. This identification commutes with the deck transformation and the specialization map. The rational nearby- and vanishing-cycle diagrams are therefore locally constant in \(\xi\). For \(m=1\) the central-fibre cycles are supported at \(p_1\) by Lemma~\ref{l:stable-fibre}. For \(m=0\) restriction projects onto the balanced summand by Lemma~\ref{l:balanced-summand}, and Proposition~\ref{p:transport} shows that this summand accounts for the entire cohomology. Both restrictions are isomorphisms on rational realization, hence also in mixed Hodge modules by conservativity. Lemma~\ref{l:trace} identifies the balanced germ with \(\tr P\). The two ambient moduli spaces have the same dimension \(r^2+1\)~\cite[Theorem 2.3]{MS}, so the normalizations agree.
\end{proof}

\subsection{Variation along the trace pencil}

\begin{lemma}\label{l:pencil-variation}
Let \(f,g\) be trace germs as in Proposition~\ref{p:germs} on the quotient \(Z\) with vertex \(o\). Suppose \((\phi_f\IC_Z)_o\) is concentrated in degree \(a\). There exist a Zariski open set \(U\subset\A^1\) containing \(0,1\) and an admissible variation of rational mixed Hodge structures on \(U\times\Gm\) whose restrictions at \(0,1\), viewed as smooth Hodge modules on \(\Gm\), are \(\mathcal H(f,o)[a]\) and \(\mathcal H(g,o)[a]\), respectively. The semisimple part of ordinary vanishing-cycle monodromy acts on the variation.
\end{lemma}
\begin{proof}
The completed Jacobi algebras are finite dimensional, so each potential is formally right equivalent to a sufficiently high polynomial truncation~\cite[Theorem 3.16]{HZ}. For each fixed matrix size the traces of a potential and its truncation are equivariantly analytically right equivalent~\cite[Proposition 6.9 and its proof]{HK}. The coordinate change and its inverse descend to the analytic quotient. Extended by the identity on \(\Gm\), they identify the corresponding analytic vanishing-cycle Hodge modules. We may therefore replace both potentials by polynomials. The polynomial substitution of Lemma~\ref{l:trace-ideals} then gives representatives with equal matrix gradient ideals at zero.

Write \(f,g\) for the resulting polynomials on \(Z\) and set \(H(z,t)=(1-t)f(z)+tg(z)\). Take \(U\) as in Lemma~\ref{l:trace-product}, put \(S=U\times\Gm\), and let \(s:S\to Z\times S\) be the vertex section. Consider the complex of algebraic mixed Hodge modules
\[
 \mathcal K=s^*\phi_{H/\xi}M,\qquad
 M=\IC_Z^H\boxtimes\Q^H_S[2].
\]
The pointed local product of Lemma~\ref{l:trace-product} preserves \(H\) and the section, so it identifies the rational intersection complexes and the nearby-cycle diagrams locally in \(t\). Translation by \(\log\xi\) identifies the exponential covers and specialization maps locally in \(\xi\). Thus the rational realization of \(\mathcal K\) is locally a fixed stalk complex tensored with \(\Q_S[2]\). At \(t=0\) the stalk complex is concentrated in degree \(a\). It follows that \(\mathcal K[a]\) has rational realization a local system shifted by \([2]\). As a smooth Hodge module on \(S\), it corresponds to an admissible variation~\cite[Theorem 3.27]{Sai}.

To identify its restrictions, fix \(t_0\in U\). Denote the inclusion of the slice \(t=t_0\) and its restriction to the zero fibre of \(H/\xi\) by \(i\). The adjunction unit and commutation of vanishing cycles with the proper map \(i\) give a comparison
\[
 i^*\phi_{H/\xi}M\ \longrightarrow\
       \phi_{H(\,\cdot\,,t_0)/\xi}\,i^*M.
\]
On the vertex section this is an isomorphism on rational realization by the pointed local product. Conservativity then identifies \((\mathcal K|_{t=t_0})[-1]\) with \(\mathcal H(H(\,\cdot\,,t_0),o)\), where \([-1]\) removes the smooth \(t\)-factor. Taking \(t_0=0,1\) gives the asserted endpoint variations. The semisimple part of the deck transformation on ordinary vanishing cycles is a Hodge endomorphism and therefore acts as a flat endomorphism of the variation.
\end{proof}

\begin{lemma}\label{l:pencil}
In Lemma~\ref{l:pencil-variation}, suppose \(a=0\) and the vanishing-cycle monodromy of \(f\) at \(o\) has finite order. Assume that, for every \(\xi\ne0\), each nonzero complex monodromy eigenspace of the variation at \((0,\xi)\) has a single Hodge type. Then the normalized monodromic stalks of \(f\) and \(g\) are isomorphic as rational monodromic mixed Hodge structures.
\end{lemma}
\begin{proof}
The deck transformation acts on the rational local system. Its order is finite at the initial endpoint and constant on the connected base \(U\times\Gm\), so it equals its semisimple part everywhere. Its complex eigenprojections preserve the weight and Hodge filtrations. On each step of either filtration, an eigenprojection is an idempotent endomorphism of a vector bundle, with locally constant rank. At \(t=0\) each filtration step on a given eigenspace is either zero or the whole eigenspace. Constancy of rank gives the same description throughout \(U\times\Gm\).

Parallel transport along a path from \(0\) to \(1\) in \(U\) is rational and preserves the complex eigenspaces, hence both filtrations. On the product \(U\times\Gm\) it commutes with transport along paths in \(\Gm\). The resulting isomorphism of endpoint variations may depend on the chosen path in \(U\). Applying \(j_!\) and the common normalization gives the claim.
\end{proof}

\subsection{The Hodge types of the ADE models}

\begin{lemma}\label{l:ade-hodge-type}
Let \(h\) be one of the ADE germs \(h_\Delta\) of Section~\ref{s:intro}, possibly stabilized by a sum of squares. For every \(\xi\in\Gm\), each nonzero complex eigenspace of ordinary vanishing-cycle monodromy on the vanishing cohomology of \(h/\xi\) at the origin has a single Hodge type.
\end{lemma}
\begin{proof}
For a weighted homogeneous isolated germ of degree one in \(k\) variables with weights \(w_i\), the positive spectral exponents lie between \(\sum_iw_i\) and \(k-\sum_iw_i\)~\cite[(1.20)]{Spec}. For \(A_m\) the one-variable weight is \(1/(m+1)\). For the plane representatives of type \(D\) and \(E\), the two weights sum to more than \(1/2\). In each case the spectral interval has length less than one. Adding a square translates both endpoints by \(1/2\) and preserves this bound.

In the convention of~\cite[(1.1)]{Spec}, an exponent \(\alpha\) contributes to Hodge filtration degree \(\lfloor k-\alpha\rfloor\) for the eigenvalue \(\exp(-2\pi i\alpha)\) of inverse geometric monodromy. Exponents giving the same eigenvalue differ by integers, so within the spectral interval they coincide, even when their multiplicity exceeds one. Each eigenspace thus has a unique Hodge filtration degree. The weighted homogeneous monodromy has finite order. The monodromy weight theorem on reduced Milnor cohomology gives weight \(k\) on the invariant part and weight \(k-1\) on all other eigenspaces~\cite[(1.3)]{Spec}. A unique weight and a unique Hodge filtration degree determine a single Hodge type. For instance, \(x^3+y^3\) of type \(D_4\) has positive exponents \(2/3,1,1,4/3\). Its two-dimensional monodromy-invariant space is entirely of type \((1,1)\).

On a disk in \(\Gm\), choose branches of \(\xi^{w_i}\). Substitution \(z_i=\xi^{w_i}y_i\) identifies \(h(z)/\xi\) analytically with \(h(y)\), with \(w_i=1/2\) for each added square. The assertion follows on every fibre.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:main}]
Davison's dimension formula settles \(n_r=0\), Lemma~\ref{l:unit} settles \(n_r=1\), and the one-variable model gives the result in length one. Suppose \(\ell\ge2\) and \(n_r>1\).

In ranks one and two, \(\tr P'\) has an isolated ADE critical point on a smooth quotient (Section~\ref{s:other}). Its perverse vanishing-cycle stalk is concentrated in degree zero, with finite monodromy. Lemma~\ref{l:ade-hodge-type} gives a single Hodge type on each eigenspace, so Lemma~\ref{l:pencil} identifies the normalized stalks of \(\tr P'\) and \(\tr W\).

For the six higher-rank entries of Section~\ref{s:cubic}, the same properties hold on the stable chart by isolation and Lemma~\ref{l:ade-hodge-type}. Lemma~\ref{l:hodge-hitchin} transfers them to \(\tr P\) by an isomorphism over \(\Gm\) compatible with monodromy. Lemma~\ref{l:pencil} then identifies the normalized stalks of \(\tr P\) and \(\tr W\). In both cases analytic right equivalence and stabilization identify the normalized ADE stalk with \(\VH_\Delta\).
\end{proof}

Write \(T\) for Davison's normalized monodromy. For \(A_k\), the reduced cohomology of the \(k+1\) roots gives the eigenvalues \(-e^{2\pi i j/(k+1)}\), \(1\le j\le k\). For \(D_4\), Thom--Sebastiani applied to \(x^3+y^3\) gives \(1,1,e^{2\pi i/3},e^{-2\pi i/3}\). The half Tate normalization cancels the sign of geometric monodromy under suspension. With \(\Phi_m\) the \(m\)-th cyclotomic polynomial, Theorem~\ref{t:main} gives the following values for \(r\ge3\) and \(n_r>1\).
\begin{center}\begin{tabular}{lcccc}
\toprule
\((\ell,r)\)& \(n_r\) & type &\(\det(tI-T)\)& order of \(T\)\\\midrule
\((4,3),(5,4),(6,5)\)&2&\(A_2\)&\(\Phi_6(t)\)&6\\
\((5,3)\)&4&\(A_4\)&\(\Phi_{10}(t)\)&10\\
\((6,3)\)&4&\(D_4\)&\((t-1)^2\Phi_3(t)\)&3\\
\((6,4)\)&3&\(A_3\)&\((t-1)\Phi_4(t)\)&4\\\bottomrule
\end{tabular}\end{center}

\section*{AI use statement}
The author used OpenAI Codex (GPT-6.2 Astra) to review the literature, develop and check mathematical arguments, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\medskip
\noindent\begin{minipage}{\textwidth}
\small\raggedright
\textbf{Yexu Xing}\\
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}
\end{document}